\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Gaussian fluctuations of free and ground-state energies in two-dimensional disordered quantum spins},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={quantum spin systems, central limit theorem, free energy, ground-state energy, Edwards-Anderson model, transverse field}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468561}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\texttt{#1}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\newcommand{\law}{\mathcal L}
\newcommand{\bl}{d_{\mathrm{BL}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Tr}{Tr}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Gaussian fluctuations of free and ground-state energies\\in two-dimensional disordered quantum spins}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
We prove a joint central limit theorem for total free and ground-state
energies of finite-range quantum spin systems on squares. Local interactions
may fail to commute and may depend on overlapping sets of independent,
identically distributed disorder variables. We assume finite local dimension and
square-integrable bounds on the interaction norms. After centering at the
finite-volume disorder means and dividing by the side length, the energies
converge in quadratic Wasserstein distance to a possibly singular Gaussian
law. Free and periodic boundaries give the same limiting covariance, even
with arbitrary deterministic operators on a strip of fixed width. The result
also holds along cooling sequences. In two dimensions the cost of cutting
a square can be as large as the fluctuations. We control the variance
of the cutting error by comparing conditional variances across scales.
For the transverse-field Edwards--Anderson model the limiting variance is
strictly positive at every finite nonnegative temperature and field for
every nonconstant iid real bond law with a finite second moment. For bonds
of fixed magnitude the proof uses cancellation between two classes of
spin histories around vertex-disjoint frustrated squares.
\end{abstract}

\section{Introduction and results}

How much does the total free energy of a large disordered spin system vary
from sample to sample? In a square of side $L$ one might expect a Gaussian
fluctuation of order $L$, as for a sum of $L^2$ independent variables.
Even cutting the square in half can cost order $L$ in energy. A comparison
with independent subsystems must therefore distinguish the systematic cost
of a cut from its random fluctuation.

Wehr and Aizenman asked about the Gaussian limit of centered extensive
energies at the square-root-volume scale
\cite[\S5.2, Remark~1, p.~301]{WA}. We give a two-dimensional answer
for finite-range interactions on full tensor products. The Gaussian limit
can have zero variance. For the transverse-field Ising model with random
bonds, we show that every nonconstant iid bond law of finite variance
produces a nonzero fluctuation, including at zero temperature.

\subsection{Local interactions and boundary conditions}

Write $\Lambda_L=\{1,\ldots,L\}^2$. Each cell carries a copy of a fixed
finite-dimensional complex Hilbert space and a disorder vector $\xi_x$.
The vectors are independent with a common law of finite second moment.
Coordinates within a vector may be dependent. We use the full tensor
product over the cells of $\Lambda_L$.

An interaction type has a finite set $D\subset\Z^2$ containing $0$, called
its footprint, and a measurable self-adjoint matrix
$\Phi((\xi_z)_{z\in D})$ on the spins in $D$. The footprint contains
both the spin support and every disorder input, even if these sets differ.
At anchor $x$ we translate this rule to $x+D$, extending the operator
by the identity elsewhere. A Hamiltonian is a sum of translates of finitely
many such types, with the following boundary choices.
\begin{itemize}
\item Free boundaries retain only footprints contained in $\Lambda_L$.
Periodic boundaries use every anchor in $\Lambda_L$ and reduce the footprint
modulo $L$ in both coordinates. We take $L$ large enough that reduction
is injective on each footprint.
\item In either case one may add a deterministic self-adjoint operator
supported on the first and last $w$ rows and columns, taken together.
The integer $w\ge0$ is fixed. The operator may depend on $L$, may couple
distant parts of this strip, and has no uniform norm bound.
\end{itemize}
For each type we assume a bound
\[
 \norm{\Phi((\xi_z)_{z\in D})}\le M_D((\xi_z)_{z\in D}),
 \qquad \E M_D^2<\infty ,
\]
where $\norm{\cdot}$ denotes operator norm. Types using the same footprint
may have different bounds. The matrices need not commute.

For a Hamiltonian $K$ use normalized trace $\tau$ and define
\[
 f_\beta(K)=
 \begin{cases}
 \tau(K) & \beta=0,\\
 -\beta^{-1}\log\tau(e^{-\beta K}) & 0<\beta<\infty,\\
 \lambda_{\min}(K) & \beta=\infty .
 \end{cases}
\]
At positive finite inverse temperature, replacing $\tau$ by ordinary trace
subtracts a deterministic constant from $f_\beta$. Normalization makes
idle spins contribute zero and gives continuity at $\beta=0$.

Consider a fixed finite list of $d$ such systems using the same disorder.
The local dimension, interaction types, inverse temperatures and boundary
choices may differ between systems. Let $p$ specify the interaction rules
and inverse temperatures of the list, and let $b$ specify its boundary
choices, including any strip operators. In varying $p$ we fix the local
dimensions, footprints, disorder law and envelopes $M_D$ common to the
family. Put
\[
 F_L=(f_{\beta_j}(K_{L,j}))_{j=1}^d,\qquad
 X_L=\frac{F_L-\E F_L}{L},\qquad
 \ell(L)=\log(2+\log L).
\]
Expectations and covariances refer to disorder. For laws on $\R^d$ we
write $W_2$ for the infimum of the root mean square Euclidean distance over
couplings, and $\bl$ for the supremum of differences of expectations in
absolute value over functions bounded by one with Lipschitz constant at
most one.

\begin{theorem}[Joint energy fluctuations]\label{thm:bulk}
Under the preceding hypotheses there are positive semidefinite matrices
$\Sigma(p)$ independent of $b$ such that
\begin{align}
 \sup_{p,b}\norm{\Cov(X_L)-\Sigma(p)}
     &\le \frac{C}{\sqrt{\ell(L)}},\label{eq:cov}\\
 \sup_{p,b} W_2\bigl(\law(X_L),N(0,\Sigma(p))\bigr)
     &\longrightarrow 0 .\label{eq:w2}
\end{align}
The bound holds for all sufficiently large $L$ and the convergence also
holds in $\bl$. For fixed interactions $\Sigma$ is continuous in the
inverse temperatures on $[0,\infty]^d$. In particular, along any sequence
of inverse temperatures converging there, the limiting Gaussian has the
covariance at the limiting temperatures.
\end{theorem}

The constant in \eqref{eq:cov} uses only the fixed geometry, list size
and second-moment bounds. The uniform convergence in \eqref{eq:w2} uses
the common envelopes. Centering is always at the exact finite-volume mean.
For example, adding a deterministic multiple of the identity on the strip
can change that mean by any prescribed amount.

\subsection{Random bonds in a transverse field}

For a square with free or periodic edges, let $E_L$ be its set of
nearest-neighbor bonds, each counted once. Write $X_x,Z_x$ for the Pauli
matrices with eigenvalues $\pm1$ acting at $x$. Consider
\begin{equation}\label{eq:ising}
 H_J=-\sum_{xy\in E_L}J_{xy}Z_xZ_y-\Gamma\sum_{x\in\Lambda_L}X_x,
 \qquad K=H_J+B_L ,
\end{equation}
where $B_L$ is any deterministic strip operator as above. For this model
use ordinary trace and temperature $T$,
\[
 F_T(K)=-T\log\Tr e^{-K/T}\quad (T>0),\qquad
 F_0(K)=\lambda_{\min}(K).
\]
The choice $\Gamma=0$ and $B_L=0$ includes the classical Ising energy.

\begin{theorem}[Transverse-field Edwards--Anderson model]\label{thm:ea}
Let the bonds in \eqref{eq:ising} be iid with any nonconstant real law
$\mu$ having finite second moment. For every fixed finite $T,\Gamma\ge0$,
\[
 \frac{F_T(K)-\E F_T(K)}{L}
    \ \xrightarrow{\ W_2\ }\ N(0,\sigma^2_{T,\Gamma}),
 \qquad
 0<\sigma^2_{T,\Gamma}=\lim_{L\to\infty}\frac{\Var F_T(K)}{L^2}<\infty .
\]
The same coefficient works for both boundary choices and all allowed
$B_L$. A finite list of such parameter pairs on common disorder has a
joint Gaussian limit, possibly with singular covariance.
\end{theorem}

To apply Theorem~\ref{thm:bulk}, group the two bonds going from each site
in the positive coordinate directions into one vector. Outgoing bonds
missing at a free boundary have unused coordinates. For periodic boundaries
the exit bonds wrap around the square. The bond norm is bounded by $|J|$.
Thus only strict positivity needs further proof, and it suffices to prove
it for free squares with $B_L=0$. When the bond magnitudes vary, a trial
state of independent dimers separates two possible energy densities on a
block. When the magnitude is fixed, the signs carry all the randomness.
We obtain a uniform energy cost for each of a family of disjoint frustrated
squares by pairing complementary edge parities in continuous time.

The scope of these results is the total energy on the full spin space.
They give no criterion for spin ordering. For instance, adding independent
random scalar multiples of the identity to a deterministic system produces
extensive variance while leaving all its eigenvectors and gaps unchanged.

\subsection{Earlier results and the role of a cut}

For the classical ferromagnetic random-field Ising model, Chatterjee
\cite[Theorems~1.1 and~1.2]{Ch} proved central limit theorems for the full
free and ground-state energies, with variance limits. His results include
all dimensions for plus and minus boundaries, under the respective
field-law hypotheses of those theorems. In dimensions at most two they also
allow general fixed boundary spins. Here the geometry is restricted to
squares in two dimensions. We allow quantum interactions, frustration and
atomic disorder, without a ferromagnetic hypothesis.

A related use of Gaussian fluctuations in quantum systems occurs in the
rounding theorem of Aizenman, Greenblatt and Lebowitz
\cite[Theorem~IV.1]{AGL}. Their construction compares two fields and
two disorder samples that agree outside a box. It averages over the
exterior and takes limits in an enclosing volume and in the field
difference \cite[(5.5)--(5.7) and Lemma~V.1]{AGL}. The central limit
theorem in \cite[Proposition~VII.1]{AGL} applies to a family satisfying
a consistency relation under conditioning on subboxes. Conditioning a
finite-box energy on a smaller box need not give the energy of that
smaller box. The interactions across its boundary still affect the
conditional mean.

Our comparison isolates this boundary effect. Write $W$ for the full
energy minus the sum of the free energies of disjoint square tiles.
Inside one tile, expose the disorder in a recursive order. On every
dyadic subsquare of side $m$, one can cancel a common interior tensor
factor at a cost of order $m$ in expectation. This bounds the change
of the conditional mean of $W$ across that subsquare. If the variance
per site were large, the conditional variances accumulated on the two
halves of a subsquare would have to differ appreciably at many scales.
A change of measure on the second half gives this implication. A
telescoping sum of squared differences rules it out. Section~\ref{sec:limit}
reduces Theorem~\ref{thm:bulk} to the resulting variance estimate, and
Section~\ref{sec:cut} proves it.

For the lower bound in Theorem~\ref{thm:ea} we use the disjoint-block
variance argument of Wehr and Aizenman
\cite[Theorem~2.3 and Lemma~4.1]{WA}. Their classical comparison in
\cite[\S5.2, pp.~300--301]{WA} also exploits suppression by frustration.
Sections~\ref{sec:signs} and~\ref{sec:magnitude} give the required
quantum energy comparisons and the block argument explicitly.

\section{From a variance estimate to the Gaussian limit}\label{sec:limit}

Two properties of the energy will be used throughout. For self-adjoint
matrices $K,K'$ on the same space,
\begin{equation}\label{eq:lipschitz}
 |f_\beta(K)-f_\beta(K')|\le\norm{K-K'} .
\end{equation}
Indeed, the ordered eigenvalues move by at most $\norm{K-K'}$ by the
min--max principle. The function of these eigenvalues defining $f_\beta$
is increasing in each one and shifts by $a$ when all shift by $a$.
For matrices on separate spaces we also have
\begin{equation}\label{eq:sum}
 f_\beta(K_1\otimes I+I\otimes K_2)=f_\beta(K_1)+f_\beta(K_2).
\end{equation}
This follows by taking products of eigenvectors. Both facts include the
two endpoints of the inverse-temperature interval.

Fix a dyadic integer $R\le L$, meaning a power of two. Starting at the
lower left corner of $\Lambda_L$, fit
$n=\lfloor L/R\rfloor^2$ disjoint squares $Q$ of side $R$ in a grid.
Fewer than $2LR$ cells remain. Let $F_Q^\circ$ be the vector of energies
of the systems restricted to $Q$, with free boundaries and no strip
operator. A comparison Hamiltonian consists of these tiles with all
remaining spins idle. By \eqref{eq:sum} its energy in each coordinate is
the corresponding component of $\sum_Q F_Q^\circ$.

\begin{proposition}[Variance of the cutting error]\label{prop:tile}
For each coordinate $j$ in Theorem~\ref{thm:bulk}, let
$W=F_{L,j}-\sum_Q F_{Q,j}^\circ$. Uniformly over $p,b$,
\begin{equation}\label{eq:tile}
 L^{-2}\Var W\le C\left(\frac1{\ell(R)}+\frac RL\right).
\end{equation}
\end{proposition}

We prove the proposition in Section~\ref{sec:cut}. Its utility is that the
right side becomes small for large tiles occupying a small fraction of the
box, with no restriction on the mean of $W$.

\begin{proof}[Proof of Theorem~\ref{thm:bulk} from Proposition~\ref{prop:tile}]
For independent blocks of variables and a square-integrable function $Y$
of them, write $Y^{(i)}$ for $Y$ with block $i$ resampled independently,
and $\mathcal G_{-i}$ for the data in all other blocks. We use
\begin{equation}\label{eq:tensor}
 \Var Y\le\sum_i\E\Var(Y\mid\mathcal G_{-i})
          =\frac12\sum_i\E(Y-Y^{(i)})^2 .
\end{equation}
In a sequential exposure, the $i$th martingale increment is the conditional
expectation of $Y-\E(Y\mid\mathcal G_{-i})$ given the first $i$ blocks,
by independence. Orthogonality and conditional Jensen give the inequality.
The equality follows by conditioning on the other blocks.

Resampling one cell changes a bounded number of terms, and the deterministic
operator cancels in the perturbation. By \eqref{eq:lipschitz} the energy
change is bounded by the sum of their original and resampled envelopes.
Its second moment is bounded uniformly. Thus \eqref{eq:tensor} gives
$\E\norm{X_L}^2\le C$ and the corresponding estimate on free tiles.

\smallskip
\noindent\textit{Covariance.}
Let $V_R$ be the covariance of $Y_Q=(F_Q^\circ-\E F_Q^\circ)/R$ and
put $Z_{L,R}=(R/L)\sum_QY_Q$. These tile vectors are iid, so
\[
 \Cov(Z_{L,R})=\frac{nR^2}{L^2} V_R,\qquad
 \E\norm{X_L-Z_{L,R}}^2\le C\left(\frac1{\ell(R)}+\frac RL\right),
\]
where the second assertion is \eqref{eq:tile} summed over the list.
Expanding the difference of the two covariance matrices and applying
Cauchy--Schwarz, using $1-nR^2/L^2\le 2R/L$, gives
\begin{equation}\label{eq:covapprox}
 \norm{\Cov(X_L)-V_R}
 \le C\left(\ell(R)^{-1/2}+\sqrt{R/L}\right).
\end{equation}
Compare two fixed dyadic sizes $R,S$ through the same $X_L$ and let
$L\to\infty$. Then
\[
 \norm{V_R-V_S}\le C\left(\ell(R)^{-1/2}+\ell(S)^{-1/2}\right).
\]
Hence $V_R$ has a uniform limit $\Sigma(p)$, positive semidefinite and
independent of $b$, with error at most $C\ell(R)^{-1/2}$. Taking the
largest dyadic $R\le\sqrt L$ in \eqref{eq:covapprox} gives \eqref{eq:cov}.
For fixed interactions, the eigenvalue formula is continuous in $\beta$
including its endpoints, by expansion at zero and domination by the lowest
eigenvalue at infinity. On a fixed free tile each absolute energy is bounded
by a finite sum of the envelopes, by \eqref{eq:lipschitz} with $K'=0$.
Dominated convergence gives continuity of $V_R$ in the inverse temperatures.
Uniform convergence passes it to $\Sigma$.

\smallskip
\noindent\textit{Gaussian approximation at fixed tile size.}
For fixed $R$ the squares $\norm{Y_Q}^2$ are uniformly integrable over $p$
by the same envelope bound. For fixed $t\in\R^d$ this implies, uniformly in
$p$,
\[
 \E e^{\,\mathrm i t^\mathsf T Y_Q/\sqrt n}
 =1-\frac{t^\mathsf T V_Rt}{2n}+o(n^{-1}).
\]
Indeed, the absolute Taylor remainder at real argument $u$ is bounded by
$C u^2\min(1,|u|)$. Split at a large fixed $\norm{Y_Q}$ and use the tail
bound before sending that cutoff to infinity. The expansion is uniform
also for $t$ in any bounded set.

Along any sequence of parameters with $L\to\infty$, pass to a subsequence
on which $V_R$ converges to some $V_*$. Raising the characteristic function
to the $n$th power and using $R\sqrt n/L\to1$ gives the limit
$\exp(-t^\mathsf T V_*t/2)$ for $Z_{L,R}$. By L\'evy's continuity theorem,
both $\law(Z_{L,R})$ and $N(0,V_R)$ converge weakly to $N(0,V_*)$ on this
subsequence. Since $\bl$ metrizes weak convergence, the subsequence argument
gives
\[
 \sup_p\bl\bigl(\law(Z_{L,R}),N(0,V_R)\bigr)\longrightarrow0
 \quad\text{for each fixed }R .
\]
The coupling above bounds the distance between the laws of $X_L$ and
$Z_{L,R}$ by $(\E\norm{X_L-Z_{L,R}}^2)^{1/2}$. Gaussian laws depend
continuously in $\bl$ on the covariance, even at singular matrices, by
their characteristic functions. This continuity is uniform on the compact
set of bounded positive semidefinite matrices under consideration.
Taking $L\to\infty$ first and then $R\to\infty$ along powers of two
proves the uniform assertion for $\bl$.

\smallskip
\noindent\textit{Quadratic Wasserstein distance.}
On any sequence of sizes tending to infinity and varying $p,b$, pass to
a subsequence with $\Sigma(p)\to\Sigma_*$. Both laws in \eqref{eq:w2}
converge weakly to $N(0,\Sigma_*)$, and \eqref{eq:cov} gives convergence
of their second moments to $\Tr\Sigma_*$. These two facts imply convergence
in $W_2$. To see this, truncate the squared norm at a large level.
Convergence of its truncated and full expectations makes the second-moment
tails uniformly small. Map the outside of a large cube to zero and round
points inside to representatives of finitely many small boxes. One may
choose the faces to have zero limiting mass by avoiding atoms of each
marginal. The root mean square cost is arbitrarily small, while on the
resulting finite set the masses converge individually and any unmatched
mass can be transported at bounded distance. The triangle inequality now
gives \eqref{eq:w2} along the subsequence, proving uniformity. Continuity
of the Gaussian law in $W_2$ follows by the same criterion. This gives the
assertion for varying inverse temperatures.
\end{proof}

\section{The variance cost of cutting a square}\label{sec:cut}

Fix one coordinate in Proposition~\ref{prop:tile}. We compare its two
Hamiltonians on the same spin space and write $W$ for their energy
difference. We first bound the part of $\Var W$ attributable to the
disorder inside one complete tile $Q$. Reveal all cells outside $Q$ at
time zero. Order the $R^2$ cells of $Q$ recursively, visiting the four
children of each dyadic square in a fixed order and completing a child
before proceeding to the next. Thus every dyadic subsquare is a consecutive
interval of the order. Let $\F_i$ denote the information after $i$ cells of
$Q$ have been revealed and set
\[
 d_i=\E(W\mid\F_i)-\E(W\mid\F_{i-1}),\qquad
 a_i=\E(d_i^2\mid\F_{i-1}).
\]
We identify a cell with its index in this order. If $H$ is a dyadic
subsquare of side $m\ge2$, write $H^-$ for its first two children together
and $H^+$ for its last two together. Each contains $m^2/2$ cells.

\subsection{Interior cancellation and local moments}

Let $r\ge1$ bound all footprint diameters in the maximum norm, rounding up
to an integer. The rim of $Q$ consists of its outer $w+5r$ layers of
cells. In this section $c,C$ denote strictly positive constants, possibly
changing between uses, controlled by the fixed data of the covariance
estimate. All probabilities include the disorder outside $Q$.

\begin{lemma}[Bounds on the exposure]\label{lem:exposure}
There are constants $B,P$ such that for every dyadic $H\subseteq Q$ of
side $m$,
\begin{align}
 \Prob\left(\left|\sum_{i\in H}d_i\right|>Bm\right)&\le C/m,
       \label{eq:osc}\\
 \Prob\left(\sum_{i\in H^+}a_i>Pm^2\right)&\le C/m\qquad(m\ge2).
       \label{eq:pred}
\end{align}
Also $\E d_i^2\le C$ for all cells and $\E d_i^4\le C$ off the rim.
\end{lemma}

\begin{proof}
\textit{Cancellation on a square.}
Remove $w+5r$ outer layers from $H$ to define a core $J$, possibly empty.
In both Hamiltonians delete every ordinary term whose footprint meets
$H$ unless the entire footprint lies in $J$. Leave the deterministic
strip operator unchanged. The terms in $J$ are the same on both sides,
since $J$ stays clear of the tile edges and any periodic seam. No other
remaining term acts on the core spins. By \eqref{eq:sum} the core
energies cancel exactly. The modified difference $\widetilde W$ uses no
disorder in $H$, since every remaining ordinary term outside the core has
footprint disjoint from $H$. This is where the full tensor product and the
inclusion of all disorder inputs in the footprint enter.

The deleted terms meet a band of bounded width along the boundary of $H$.
Indeed, a footprint meeting $H$ and extending outside the core has a
cell in $H$ within $w+6r$ layers of that boundary. This count also
covers wrapped terms. If the core is empty then $m$ is bounded in terms
of $w,r$. Each cell belongs to a bounded number of footprints in each
Hamiltonian, so the total number of deletions is at most $Cm$.
Let $S$ be the sum of their envelopes, counting both Hamiltonians.
Each summand shares disorder with at most a bounded number of other
summands. From \eqref{eq:lipschitz}, independence and Cauchy--Schwarz,
\[
 |W-\widetilde W|\le S,\qquad \E S\le Cm,\qquad \Var S\le Cm .
\]

Write $j+1,\ldots,k$ for the indices of $H$. Independence gives
$\E(\widetilde W\mid\F_k)=\E(\widetilde W\mid\F_j)$, whence
\[
 \left|\sum_{i\in H}d_i\right|
   \le \E(S\mid\F_k)+\E(S\mid\F_j).
\]
Each conditional expectation has mean at most $Cm$ and variance at most
$Cm$ under the full law. Chebyshev's inequality proves \eqref{eq:osc}
for a sufficiently large $B$.

\smallskip
\noindent\textit{Two bounds on one resampling.}
Let $W^{(i)}$ use an independent copy of cell $i$. Independence gives
\[
 d_i=\E(W-W^{(i)}\mid\F_i).
\]
A first bound $|W-W^{(i)}|\le A_i$ uses \eqref{eq:lipschitz} on both
Hamiltonians, summing original and resampled envelopes of all terms whose
footprints contain $i$. It has $\E A_i^2\le C$ and uses only the copy
and cells within distance $r$ of $i$, allowing periodic wraps.

For $i$ off the rim, take the ball of radius $3r$ about $i$ in the
maximum norm. In both Hamiltonians erase the terms whose footprints meet
the ball and its complement. The identical interior tensor factor cancels,
so the modified difference is unchanged by resampling $i$. The crossing
footprints avoid the ball of radius $r$, since their diameter is at most
$r$ and they reach outside the ball of radius $3r$. Consequently their
envelopes are unchanged by resampling, and
\[
 |W-W^{(i)}|\le B_i,
 \qquad B_i=2\sum_{\text{crossing terms in both Hamiltonians}} M_D ,
\]
where each envelope is evaluated at the translated inputs of its term.
This sum has boundedly many summands, so $\E B_i^2\le C$. Its inputs
are disjoint from those of $A_i$. This independence gives the fourth
moment that an individual envelope may lack. Put $G_i=\min(A_i,B_i)$
off the rim and $G_i=A_i$ on it. Then off the rim
\[
 \E G_i^4\le\E(A_i^2 B_i^2)=\E A_i^2\,\E B_i^2\le C .
\]
The claimed moments of $d_i$ follow by conditional Jensen.

\smallskip
\noindent\textit{A predictable upper bound.}
Again by Jensen,
\[
 a_i\le h_i:=\E(G_i^2\mid\F_{i-1}).
\]
Although $a_i$ involves the global energy, $h_i$ is a function only of
already revealed cells within distance $4r$ of $i$, allowing wraps.
Indeed the other inputs of $G_i$, including the copy, are integrated
out against their independent laws. We have $\E h_i\le C$ everywhere
and $\E h_i^2\le C$ off the rim. Thus the off-rim sum of $h_i$ in $H^+$
has mean at most $Cm^2$ and variance at most $Cm^2$ by bounded overlap.
The rim meets $H$ in at most $Cm$ cells, whose contribution has mean at
most $Cm$. For large fixed $P$, Chebyshev's inequality on the first sum
and Markov's inequality on the second yield \eqref{eq:pred}.
\end{proof}

\subsection{Conditional variances across scales}

We will give greater weight to positive increments in the second half
of a square. The bound \eqref{eq:osc} limits how much they can accumulate.
The resulting change of measure forces a discrepancy between the
conditional variances of the two halves whenever the variance per site
is large. The same array of conditional variances must serve all scales.

\begin{lemma}[Conditional variance of a tile]\label{lem:multi}
With the exposure above,
\[
 \E\Var(W\mid\F_0)=\sum_{i=1}^{R^2}\E d_i^2
          \le \frac{CR^2}{\ell(R)} .
\]
\end{lemma}

\begin{proof}
Orthogonality gives the equality. Let $D_0=R^{1/4}$ and truncate the
conditional second moments by setting
\[
 q_i=\E\bigl(d_i^2\ind_{\{|d_i|\le D_0\}}\mid\F_{i-1}\bigr),
 \qquad
 v=R^{-2}\sum_i\E q_i .
\]
Lemma~\ref{lem:exposure} implies
\begin{equation}\label{eq:truncate}
 R^{-2}\sum_i \E q_i^2\le C,\qquad
 0\le R^{-2}\sum_i\E d_i^2-v\le C(D_0^{-2}+R^{-1}).
\end{equation}
Off the rim, Jensen bounds $\E q_i^2$ by $\E d_i^4$, and discarded second
moments by $\E d_i^4/D_0^2$. On the $O(R)$ rim cells use
$q_i^2\le D_0^2q_i$ for the first assertion and discard the full second
moment for the second. In particular $v\le C$.

\smallskip
\noindent\textit{A telescoping bound.}
For each dyadic $2\le m\le R$ pick a uniform square $H$ from the
partition of $Q$ at side $m$, independently of the disorder. Reveal
this choice initially, so it does not affect the increments or their
conditional moments. Use the two averages
\[
 A=\frac2{m^2}\sum_{i\in H^-}q_i,\qquad
 D=\frac2{m^2}\sum_{i\in H^+}q_i,\qquad
 \delta_m=\E(A-D)^2 .
\]
Here the expectation includes the choice of square. We have
\begin{equation}\label{eq:telescope}
 \E[(A+D)/2]=v,\qquad \E A^2\le C,\qquad
 \sum_{\substack{2\le m\le R\\m\ \mathrm{dyadic}}}\delta_m\le C .
\end{equation}
The first two assertions follow by averaging and \eqref{eq:truncate}.
For the third, fix the entire array $(q_i)$. At each scale take the
spatial mean of the squared averages of $q_i$ on its squares. Refining
a square to its halves increases its contribution, before weighting by
area fraction, by
\[
 \frac{A^2+D^2}{2}-\left(\frac{A+D}{2}\right)^2
 =\frac{(A-D)^2}{4}.
\]
Refining the halves to the four children can only increase the mean
further. Telescope down to the individual cells, then take expectations
and apply \eqref{eq:truncate}.

\smallskip
\noindent\textit{A lower bound at every large scale.}
It suffices to consider $v\ge1/\ell(R)$ and $R$ sufficiently large.
We claim that for every dyadic $\sqrt R\le m\le R$,
\begin{equation}\label{eq:lower}
 \delta_m\ge c\exp(-C/v).
\end{equation}
If $\delta_m\ge v^2/4$ this follows from $0<v\le C$. Otherwise
$|\E(A-D)|<v/2$, so $\E A\ge3v/4$. The event
$U=\{A\ge v/2\}$ is known by the midpoint of $H$. Cauchy--Schwarz gives
\[
 v/4\le \E(A\ind_U)\le(\E A^2)^{1/2}\Prob(U)^{1/2},
 \qquad \Prob(U)\ge c v^2 .
\]
We will show that $\Prob(D<v/4\mid U)\ge\tfrac12 e^{-C/v}$.

Choose a large constant $K_0$ independent of $R$, and let
$\lambda=K_0/v$, $u=\lambda/m$. Since $v\ge1/\ell(R)$, we have
$uD_0\le K_0\ell(R)R^{-1/4}=o(1)$. To avoid any exponential moment
assumption on $d_i$, take
\[
 g(x)=
 \begin{cases}
 e^x & x\le1,\\
 1+x & x>1 .
 \end{cases}
\]
Taylor's formula on the exponential piece and direct comparison on the
linear piece give
\[
 1+x+c x^2\ind_{\{|x|\le1\}}\le g(x)\le e^x,\qquad
 g(x)^2\le 1+2x+Cx^2 .
\]
For $x<-1$ the lower bound follows from $e^x\ge1+x$, and the second
derivative of $e^{2x}$ is bounded on $(-\infty,1]$.

On $H^+$ multiply the factors
\[
 M_i=\frac{g(ud_i)}{\E(g(ud_i)\mid\F_{i-1})}
\]
until just before the running sum of $a_i$ would exceed $Pm^2$.
From that index onward use factors one. This stopping rule is predictable
because $a_i$ is known before the $i$th reveal. Let $M$ be the final
product. For large $R$ the denominator of $M_i$ is at least
$1+c u^2q_i$ since $uD_0\le1$ and $\E(d_i\mid\F_{i-1})=0$. The
conditional second moment of the factor satisfies
\[
 \E(M_i^2\mid\F_{i-1})\le 1+C u^2 a_i\le e^{C u^2a_i}.
\]
Each included factor has conditional mean one. The squared running
product multiplied by $\exp(-Cu^2\sum_{\rm included}a_i)$ is a
supermartingale, by the last inequality. Hence
\begin{equation}\label{eq:weight}
 \E(M\ind_U)=\Prob(U),\qquad
 \E M^2\le e^{CP\lambda^2}.
\end{equation}

Let $\mathcal B$ be the event that stopping occurs or that
$|\sum_{i\in H^+}d_i|>Bm$. The two children in $H^+$ have side $m/2$,
so applying \eqref{eq:osc} to both of them and \eqref{eq:pred} to $H$
gives $\Prob(\mathcal B)\le C/m$. These are unconditional estimates, which
suffice since by \eqref{eq:weight}
\[
 \E(M\ind_{\mathcal B})
 \le C R^{-1/4}\exp\!\bigl(CP K_0^2\ell(R)^2\bigr)
 =o(\ell(R)^{-2})\le \tfrac14\Prob(U)
\]
for sufficiently large $R$ at fixed $K_0$. Here $\ell(R)^2=o(\log R)$.

On $\mathcal B^c$ every factor is included and $u^2q_i\le u^2D_0^2=o(1)$.
Using the denominator bound and $g(x)\le e^x$ gives
\[
 \log M\le u\sum_{i\in H^+}d_i-c u^2\sum_{i\in H^+}q_i
          \le \lambda B-c'\lambda^2D .
\]
When $D\ge v/4$, the last expression is at most
$(K_0B-c'K_0^2/4)/v$. Since $v\le C$, we can fix $K_0$ large enough
that this is at most $-\log 4$ for every allowed $v$. For smaller $D$
we still have $M\le e^{\lambda B}$ on $\mathcal B^c$.
Splitting the first identity in \eqref{eq:weight} over the exceptional
event and the two ranges of $D$ yields
\[
 \Prob(U)\le \tfrac14\Prob(U)+\tfrac14\Prob(U)
                 + e^{\lambda B}\Prob(U,\ D<v/4).
\]
On the event in the last term, $A-D\ge v/4$. Consequently
\[
 \delta_m\ge \frac{v^2}{32}\,e^{-K_0B/v}\Prob(U)
           \ge c v^4 e^{-K_0B/v}\ge c' e^{-C/v}.
\]
This proves \eqref{eq:lower}.

There are at least $(\log_2 R)/2$ scales in this range. Summing
\eqref{eq:lower} and using \eqref{eq:telescope} gives
$\log R\le C e^{C/v}$ and hence $v\le C/\ell(R)$. This also covers the
case $v<1/\ell(R)$. The loss in \eqref{eq:truncate} is $O(R^{-1/2})$,
and bounded sizes follow from the second moments. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tile}]
Use \eqref{eq:tensor} for the independent blocks given by complete tiles
and individual leftover cells. Lemma~\ref{lem:multi} bounds each complete
tile's contribution by $CR^2/\ell(R)$. The one-cell resampling bound
in Lemma~\ref{lem:exposure} costs at most a constant per leftover cell,
using only the first bound $A_i$ there. Thus
\[
 \Var W\le C\left(\lfloor L/R\rfloor^2 R^2/\ell(R)+LR\right).
\]
Division by $L^2$ proves \eqref{eq:tile}.
\end{proof}

\section{Frustrated squares in a transverse field}\label{sec:signs}

In this section $B_L=0$ in \eqref{eq:ising}, all bonds have magnitude
one, and the graph is a free square with $L\ge2$ or a periodic square
with $L\ge3$. We write $F_J(T)=F_T(H_J)$ and use $+$ for the assignment
with every bond positive. A unit square is frustrated if the product of
its four perimeter signs is negative. We first work with fixed signs.

\begin{proposition}[Cost of frustration]\label{prop:penalty}
Suppose that $k$ vertex-disjoint unit squares are frustrated. For finite
$T_*,G\ge0$ set
\[
 s=(1+G+T_*)^{-1},\qquad r_0=e^{-16Gs}\tanh^4 s,\qquad
 \rho=\frac{1-r_0}{1+r_0},\qquad
 \kappa=\frac{-\log\rho}{2s}>0.
\]
Then for $0\le T\le T_*$ and $0\le\Gamma\le G$,
\[
 F_J(T)-F_+(T)\ge\kappa k .
\]
\end{proposition}

\begin{proof}
\textit{One time interval.}
Conjugate by the product of the single-spin Hadamard matrices, which
interchange $X$ and $Z$. In the resulting computational basis the
generator $-H_J$ becomes $D+\sum_e J_e A_e$, where $D$ is diagonal with
$D(\sigma)=\Gamma\sum_x\sigma_x$ for $\sigma\in\{\pm1\}^{\Lambda_L}$,
and $A_{xy}$ flips both endpoint bits. Write
$K_J(u)=\exp(u(D+\sum_e J_e A_e))$. We show that for all basis vectors
$\eta,\sigma$ and all $s\le u\le2s$,
\begin{equation}\label{eq:kernel}
 |K_J(u)_{\eta\sigma}|\le\rho^k K_+(u)_{\eta\sigma}.
\end{equation}

Give each edge an independent rate-one Poisson clock on $[0,u]$. Starting
at $S_0=\sigma$, flip the two endpoints at every ring. Write $N_e(t)$
for the count on edge $e$ up to time $t$, and $N_e=N_e(u)$. With
expectation over these clocks,
\begin{equation}\label{eq:poisson}
 K_J(u)_{\eta\sigma}=e^{u|E_L|}\E_{\rm clocks}\!
 \left[\ind_{\{S_u=\eta\}}\exp\!\left(\int_0^u D(S_t)\,dt\right)
       \prod_{e\in E_L} J_e^{N_e}\right].
\end{equation}
Indeed, the joint density of an ordered list of rings with specified
edge labels on the time simplex is $e^{-u|E_L|}$. After cancellation
with the prefactor, the diagonal holding factors between consecutive
rings and the signed flips give exactly the expansion obtained by iterating
\[
 K_J(u)=e^{uD}
    +\int_0^u e^{(u-t)D}\left(\sum_e J_e A_e\right)K_J(t)\,dt .
\]
The sum of absolute contributions at order $j$ is bounded by
$e^{u\Gamma|\Lambda_L|}(u|E_L|)^j/j!$. In particular $K_+(u)$ is
entrywise nonnegative.

\smallskip
\noindent\textit{Two complementary parities.}
Fix the complete histories of every clock except the four perimeter
clocks of each selected square. The remaining clocks are independent.
At each vertex $x$,
\[
 S_t(x)=\sigma_x(-1)^{\sum_{e\ni x}N_e(t)}.
\]
Thus at a vertex of a selected square the fixed histories contribute a
known time-dependent multiplier. The unfixed part uses only the two
incident perimeter clocks of that square. This remains true if a fixed
edge connects two selected squares. Both the endpoint indicator and the
exponential in \eqref{eq:poisson} factor into an outside contribution
and separate factors for the selected squares, since $D$ is a sum over
vertices. The fixed sign factor has absolute value one.

For each selected square the target endpoint prescribes the sum modulo
two of the two incident perimeter count parities at each vertex. If this
system is inconsistent, both conditional contributions vanish. Otherwise
there are exactly two solutions. Choosing the bit on one edge determines
the next three in order, and complementing all four bits preserves every
equation. The two solutions carry opposite signs in \eqref{eq:poisson}
because the product of the four signs is $-1$.

Let $a,b$ be the two positive masses obtained by integrating the
four-vertex exponential weight over all clock histories in the respective
parity classes. This weight lies between $e^{-4\Gamma u}$ and
$e^{4\Gamma u}$. For a Poisson count of mean $u$, the probabilities of
odd and even parity are $e^{-u}\sinh u$ and $e^{-u}\cosh u$, respectively.
The ratio of the smaller to the larger unweighted mass of two complementary
classes is therefore at least $\tanh^4 u$. It follows that
\[
 \frac{\min(a,b)}{\max(a,b)}
    \ge e^{-8\Gamma u}\tanh^4 u\ge r_0,\qquad
 |a-b|\le\rho(a+b).
\]
The signed and all-positive contributions from this square have absolute
values $|a-b|$ and $a+b$. Multiplying the inequalities for the independent
squares and applying the triangle inequality when averaging the fixed
histories proves \eqref{eq:kernel}.

\smallskip
\noindent\textit{Accumulating the penalty.}
For any $\beta\ge s$ let $n=\lfloor\beta/s\rfloor$ and $u=\beta/n$.
Then $s\le u\le2s$ and $n/\beta\ge1/(2s)$. Expand the trace of
$K_J(u)^n$ in the intermediate basis states and apply \eqref{eq:kernel}
to every factor. This gives
\[
 0<\Tr e^{-\beta H_J}\le\rho^{kn}\Tr e^{-\beta H_+}.
\]
Taking logarithms proves the inequality for $T=1/\beta$, including all
$0<T\le T_*$. For each fixed $L$ the spectral sum gives
\[
 F_J(0)-|\Lambda_L|\log(2)/\beta\le F_J(1/\beta)\le F_J(0).
\]
Letting $\beta\to\infty$ gives the same penalty at zero temperature,
even when $T_*=0$.
\end{proof}

\subsection{Variance for arbitrary sign bias}

We recall the projection step of \cite[Lemma~4.1]{WA}. For a family of
disjoint square blocks $B$, let $\mathcal I_B$ contain the ordinary
internal bonds of $B$, excluding any periodic wraps. For a square-integrable
energy or its negative $Y$, define
$Y_B=\E(Y\mid J_{\mathcal I_B})-\E Y$. Independence gives orthogonality
between distinct $Y_B$, and
$\E[(Y-\E Y)Y_B]=\E Y_B^2$. Expanding the square of
$Y-\E Y-\sum_B Y_B$ gives
\begin{equation}\label{eq:projection}
 \Var Y\ge\sum_B\Var Y_B .
\end{equation}
The block size can be large but fixed. Two patterns of very small positive
probability on a block suffice if they separate the conditional means.

\begin{proposition}[Random sign bonds]\label{prop:sign}
In the unperturbed squares of this section, let the bond signs be
independent with $\Prob(J_e=1)=p_+\in(0,1)$. For any finite $T_*,G\ge0$
there is $c=c(p_+,T_*,G)>0$ such that
\[
 cL^2\le\Var F_J(T)\le 2L^2
\]
for every allowed size, $0\le T\le T_*$ and $0\le\Gamma\le G$.
\end{proposition}

\begin{proof}
A sign change perturbs the Hamiltonian by norm two.
By \eqref{eq:lipschitz} the conditional variance in one sign given all
the others is at most $4p_+(1-p_+)\le1$. There are at most $2L^2$ bonds,
so \eqref{eq:tensor} gives the upper bound.

Use $\kappa$ from Proposition~\ref{prop:penalty}. Choose an even integer
$b>32/\kappa$ and set
\[
 q=\min(p_+,1-p_+),\qquad \delta=\kappa b^2/4-8b>0.
\]
For $L\ge b$ use $\lfloor L/b\rfloor^2$ disjoint $b\times b$ vertex
blocks. In one block $B$ compare the all-positive assignment on
$\mathcal I_B$ with the following pattern. Partition $B$ into $b^2/4$
disjoint $2\times2$ vertex squares and make one perimeter edge of each
negative, keeping the other bonds positive.

Hold all remaining signs fixed and delete the bonds incident on $B$
outside $\mathcal I_B$. There are at most $4b$ of them by the count of
missing incidences of a free block, including any wraps with both ends
in $B$. The disconnected energy is additive by \eqref{eq:sum}, which
also holds for ordinary trace. In the isolated block the second assignment
costs at least $\kappa b^2/4$ more by Proposition~\ref{prop:penalty}.
Restoring the deleted bonds changes each of the two energies by at most
$4b$. The second pattern thus costs at least $\delta$ more uniformly in
the other signs. The same separation survives averaging those signs.

Each pattern has probability at least $q^{2b^2}$. For any centering
constant the sum of the two squared deviations is at least $\delta^2/2$,
so $\Var Y_B\ge q^{2b^2}\delta^2/2$ for $Y=F_J(T)$. As
$\lfloor L/b\rfloor\ge L/(2b)$, \eqref{eq:projection} gives
\[
 \Var F_J(T)\ge L^2 q^{2b^2}\delta^2/(8b^2).
\]
For $L<b$ the all-positive graph and a graph with just one negative
edge on a unit square each have probability at least $q^{2b^2}$.
Their energies differ by at least $\kappa$. Thus in all sizes one can
take $c=q^{2b^2}\min(\delta^2,4\kappa^2)/(8b^2)$.
\end{proof}

\section{Varying bond magnitudes}\label{sec:magnitude}

\begin{proof}[Proof of Theorem~\ref{thm:ea}]
By the reduction following the theorem it suffices to establish a strictly
positive lower limit for $L^{-2}\Var F_T(H_J)$ in free squares. If
$|J|=a$ almost surely, nonconstancy forces $a>0$ and both signs to have
positive probability. Dividing the Hamiltonian and $T$ by $a$ gives
the unit sign model at field $\Gamma/a$ and temperature $T/a$. Its
energy is multiplied by $a$ upon returning to the original units,
including at zero temperature. Proposition~\ref{prop:sign} proves the
claim in this case.

\smallskip
\noindent\textit{A separation on an isolated block.}
Otherwise take two points $a_0,a_1$ of the support of $\mu$ with
$r=|a_0|<s=|a_1|$. On a free even $b\times b$ block let $P(t)$ be
minus the energy $F_T$ when all internal bonds equal $t$. Conjugating by
the product of $X_x$ on one sublattice changes $t$ to $-t$ without
altering the transverse field. Thus $P$ is even. It is convex by the
finite-dimensional Gibbs variational formula
\[
 -F_T(H)=\sup_{\omega}
 \bigl\{-\Tr(\omega H)+T S(\omega)\bigr\},\qquad
 S(\omega)=-\Tr(\omega\log\omega),
\]
where $\omega$ ranges over density matrices. Indeed, every expression
inside the supremum is affine in $t$. At zero temperature the formula
is the variational characterization of the lowest eigenvalue.

Choose a perfect matching in the block, for example horizontal pairs
in each row. At strength $s$ take a product state over its $b^2/2$
dimers, each in the Gibbs state of
\[
 H_{\rm pair}=-sZ_1Z_2-\Gamma(X_1+X_2)
\]
or the normalized projector on its ground space at $T=0$. Each factor
is invariant under conjugation by $X_1X_2$, so each one-site $Z$ mean
vanishes. Every other edge joins two different dimers and has zero
$ZZ$ expectation. The entropy is additive in the product state.

In the joint $X$ basis, $Z_1Z_2$ flips both eigenvalues. In the
$X_1X_2=1$ sector the field term has diagonal entries $\pm2\Gamma$ and
in the other sector it vanishes. The two pairs of eigenvalues are
$\pm\sqrt{s^2+4\Gamma^2}$ and $\pm s$. The gain in minus free energy
over two uncoupled spins is therefore
\[
 \Delta=
 \begin{cases}
 T\log\displaystyle\frac{\cosh(\sqrt{s^2+4\Gamma^2}/T)+\cosh(s/T)}
                            {\cosh(2\Gamma/T)+1} & T>0,\\[5pt]
 \sqrt{s^2+4\Gamma^2}-2\Gamma & T=0 .
 \end{cases}
\]
It is strictly positive since $s>0$. The product trial state gives
$P(s)-P(0)\ge b^2\Delta/2$. Applying convexity at
$r=(r/s)s+(1-r/s)0$ and using evenness yields
\begin{equation}\label{eq:gain}
 P(a_1)-P(a_0)\ge (1-r/s)(P(s)-P(0))\ge c_0 b^2,
 \qquad c_0=(1-r/s)\Delta/2>0.
\end{equation}

\smallskip
\noindent\textit{Projection in the full square.}
Take $Y=-F_T(H_J)$ in a free square. For each disjoint block $B$ as in
\eqref{eq:projection}, cut all edges leaving it. Their total absolute
strength has conditional expectation at most $4b\,\E|J|$ given the
internal bonds. Thus $\E(Y\mid J_{\mathcal I_B})$ differs from the
isolated block's minus free energy plus a constant independent of the
internal bonds by at most $4b\,\E|J|$. This uses \eqref{eq:lipschitz},
additivity and independence, with no uniform bound on an exterior bond.

Choose $\epsilon<c_0/16$ positive so the intervals of radius $\epsilon$
about $a_0,a_1$ are disjoint. Choose $b$ even and large enough that
$8b\,\E|J|\le c_0 b^2/4$. For $i=0,1$, the event that every internal
bond lies in the interval about $a_i$ has probability
\[
 p_i=\mu((a_i-\epsilon,a_i+\epsilon))^{2b(b-1)}>0 .
\]
On this event the isolated block's minus free energy differs from
$P(a_i)$ by at most $2b^2\epsilon$. By \eqref{eq:gain} the two ranges
of conditional means are separated by at least
\[
 c_0 b^2-4b^2\epsilon-8b\,\E|J|\ge c_0 b^2/2 .
\]
Comparing two independent copies of the internal bonds, in either order
of the two events, gives $\Var Y_B\ge p_0p_1(c_0 b^2/2)^2$. Applying
\eqref{eq:projection} over $\lfloor L/b\rfloor^2$ blocks yields
\[
 \liminf_{L\to\infty}L^{-2}\Var F_T(H_J)
 \ge p_0p_1 c_0^2 b^2/4>0 .
\]
This completes the proof.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{9}

\bibitem{AGL}
Michael Aizenman, Rafael L. Greenblatt, and Joel L. Lebowitz.
Proof of rounding by quenched disorder of first order transitions in
low-dimensional quantum systems.
\emph{Journal of Mathematical Physics} \textbf{53} (2012), 023301.
\doi{10.1063/1.3679069}. Locators refer to \arxiv{1104.3515v3}.

\bibitem{Ch}
Sourav Chatterjee.
Central limit theorem for the free energy of the random field Ising model.
\emph{Journal of Statistical Physics} \textbf{175} (2019), 185--202.
\doi{10.1007/s10955-019-02249-9}. Locators refer to \arxiv{1710.09013v3}.

\bibitem{WA}
Jan Wehr and Michael Aizenman.
Fluctuations of extensive functions of quenched random couplings.
\emph{Journal of Statistical Physics} \textbf{60} (1990), 287--306.
\doi{10.1007/BF01314921}.

\end{thebibliography}
\end{document}